\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\usepackage{graphicx}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\MCov}{MCov}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={Covariance rigidity and Bass calibration for arbitrary convolution pairs}}
\title{Covariance rigidity and Bass calibration for arbitrary convolution pairs}
\author{Eren Ercan}\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
For every second-moment initial law, every centered second-moment reference
and every positive definite linear map, the associated convolution pair
admits calibration from every square-integrable initialization, including
randomized starts on an enlarged initial space. The convex subgradient
flow and proximal algorithm converge in the complete conditional
martingale laws with a universal inverse-square-root time bound.
The reference may be atomic and the initial support unbounded.
An exact identity separates the variational energy and the conditional-law
error in the dissipation of latent distance. A quadratic transport identity
describes the entire convolution functional. We also characterize equality
in the covariance upper bound for arbitrary endpoint pairs and quantify its
deficit by transport to the corresponding convolution law.

For Gaussian references and Gaussian endpoint pairs with a positive definite
covariance gap, every jointly Gaussian initialization converges exponentially.
The initial covariance may be singular, and the matrices need not commute.
We give the complete matrix flow, an explicit curvature modulus, and an exact
Hessian formula comprising posterior covariance and a nonnegative Sylvester
correction.  At a zero covariance gap the latent matrix has no finite
stationary point.  In commuting coordinates we determine the sharp
$t^{1/3}$ latent escape and $t^{-1/3}$ adapted-law convergence, together with
the exact energy and residual asymptotics.
\end{abstract}
\maketitle

\section{Introduction}
The generalized Bass problem chooses a martingale coupling of two laws by
maximizing the covariance of each conditional terminal law with a prescribed
reference. We extend the quadratic convolution identity from
\cite[Example~17.27]{Ercan} to the entire calibration process and to
arbitrary endpoint pairs. Let $\mu,q\in\mathcal P_2(\mathbb R^d)$,
assume that $q$ is centered, and fix a symmetric positive definite matrix $P$.
If
\[
 \nu=\mu*(P_\#q),
\]
then the additive martingale $Y=X+P\Xi$, with $(X,\Xi)\sim\mu\otimes q$,
is the unique optimal martingale law.  Its lifted latent minimizer is
$Z_*=P^{-1}X$.

The central estimate concerns every square-integrable start of the convex
subgradient flow.  At time $t$, let $Y_t$ be an optimal allocation from
$Z_t+\Xi$ to the fixed terminal law, chosen to represent the flow's
subgradient.  With
$D_0=\inf_{c\in\mathbb R^d}\|Z_0-Z_*-c\|_2$ and
$B=\operatorname{tr}(P\operatorname{Cov}(q))$, we prove
\begin{equation}\label{CG-eq:intromain}
 4t\{V(Z_t)-B\}
   +t\E|Y_t-X-P\Xi|_{P^{-1}}^2\le D_0^2.
\end{equation}
Both endpoint marginals of $(X,Y_t)$ are exact at every time.  Conditioning
the last error on $X$ gives convergence of the full conditional laws, with
the same estimate for the proximal algorithm after replacing $t$ by its
cumulative step time.  The statement requires only second moments.  It
therefore applies to references with atoms, reducible pairs and unbounded
initial laws. The initialization may depend on additional randomness on
the initial probability space. We also obtain an exact representation
of the energy as a quadratic latent distance minus a quadratic transport
distance, together with a global upper quadratic bound.

The same quadratic calculation identifies precisely when an arbitrary
endpoint pair saturates the covariance upper bound.  If the reference
covariance is $Q\succ0$ and the endpoint covariance gap is $\Delta\succ0$,
let $P\succ0$ solve $PQP=\Delta$.  The deficit of every martingale
allocation is exactly half its squared distance, in the $P^{-1}$ metric,
from the independent additive construction.  Thus the covariance upper
bound is attained exactly when the terminal law is the corresponding
convolution.  A nearly optimal allocation is quantitatively close to that
convolution model whenever the covariance deficit is small.

Gaussian endpoints give a further explicit theory.  Their latent flow
preserves joint Gaussianity with the prescribed initial variable.  Gaussian
regression separates the Hessian into conditional uncertainty and an exact
matrix correction.  The resulting positive curvature gives exponential
convergence for all jointly Gaussian starts, including when the initial
law has singular covariance.  A vanishing covariance gap changes the
behavior: the conditional laws still converge, while the latent coordinates
escape at a calculable rate.

\begin{table}[ht]
\caption{Hypotheses and conclusions. All statements concern the complete
conditional laws or matrix constructions indicated in the middle column.}
\label{CG-tab:guide}
\small
\begin{tabularx}{\textwidth}{@{}p{.25\textwidth}Xp{.18\textwidth}@{}}
\toprule
Setting & Mathematical conclusion & Result\\\midrule
Arbitrary endpoints; $Q,\Delta\succ0$ & Exact covariance deficit; equality
if and only if the endpoint is an additive convolution; quantitative
conditional-law bound & Theorem~\ref{CV-thm:rigidity}\\[5pt]
Arbitrary $\mathcal P_2$ convolution pair; $P\succ0$ & Explicit latent
minimizer; every $L^2$ start calibrates the complete conditional laws;
joint bound \eqref{CG-eq:intromain} & Theorem~\ref{CV-thm:convolutionflow}\\[5pt]
Convolution functional on any initial base & Exact quadratic transport
representation and global energy and residual bounds &
Corollary~\ref{CV-cor:landscape}\\[5pt]
Gaussian endpoints and reference; $\Delta\succ0$ & Exponential flow from
every jointly Gaussian start, with singular initial covariance allowed
and no commutation assumption & Theorem~\ref{BF-thm:gaussianmatrix}\\[5pt]
Gaussian matrix functional & Exact posterior/Sylvester Hessian and
analytic covariance sensitivity & Proposition~\ref{BF-prop:gaussianexacthessian};
Corollary~\ref{BF-cor:gaussiansensitivity}\\[5pt]
Commuting Gaussian data; zero and positive covariance gaps & Sharp latent,
energy, residual and adapted-law asymptotics in every coordinate &
Proposition~\ref{BF-prop:gaussianboundary}; Corollary~\ref{BF-cor:gaussianadaptedexact}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Notation and relation to earlier work}
For probability laws $\alpha,\beta\in\mathcal P_2(\mathbb R^d)$, put
\[
 \MCov(\alpha,\beta)=
  \sup_{\theta\in\Pi(\alpha,\beta)}\int u\cdot v\,\theta(du,dv).
\]
If $\mathcal M(\mu,\nu)$ denotes the martingale couplings, the generalized
Bass value is
\[
 P_q(\mu,\nu)=\sup_{\pi\in\mathcal M(\mu,\nu)}
       \int\MCov(q,\pi_x)\,\mu(dx).
\]
The initial and terminal variables have the same mean.  For the Gaussian
calculations we center this mean at zero; translations recover the general
case.  Matrix inequalities use the Loewner order, $\|\cdot\|_F$ is the
Frobenius norm, and $\|\cdot\|_*$ is the nuclear norm.

The Bass functional and its gradient flow were developed in
\cite{Bass,BF-BPS}; generalized references are treated in \cite{QB-Tsch}.
The martingale Benamou--Brenier formulation and its adapted-transport
interpretation are established in \cite{BBHK}.  Theorem~18.9 and
Corollary~18.13 of the September manuscript \cite{Ercan} prove exponential
convergence in every dimension under the compact-interior initial-support
hypothesis, with an arbitrary second-moment terminal law.  The companion
paper \cite{FocusedBass} gives a focused account, sharp tail rates and
further calibration results.  Litvinov's later work \cite{Litvinov} gives
bounded-slice curvature and exponential convergence for compact targets.
The convolution and Gaussian results here cover explicit classes with
unbounded initial support and permit singular references in
Theorem~\ref{CV-thm:convolutionflow}.
The additive optimizer, its quadratic potential and the exact deficit
for martingale allocations were already established in
\cite[Example~17.27]{Ercan}. The present results add arbitrary-endpoint
rigidity, the off-stationary identity, full conditional-law calibration
and the Gaussian flow and boundary analysis.

The Gaussian covariance transport formula is classical; we use the form
recorded by Gelbrich \cite{Gelbrich1990}.  The spectral derivative machinery
underlying matrix norm Hessians is also classical \cite{LewisSendov2001}.
Our proofs retain the covariance and conditional maps in the Bass
functional to obtain the exact deficit, regression decomposition and flow
bounds.  The generic proximal energy and residual estimates have their
classical optimization attributions \cite{THG,GuYang}; the new error term in
\eqref{CG-eq:intromain} controls the entire calibrated martingale kernel.

\section{Covariance bounds, rigidity and calibration of convolution pairs}
\label{CV-sec:rigidity}
Example~17.27 of the September manuscript~\cite{Ercan} gives the
quadratic convolution model, its explicit common potential and its exact
martingale-allocation deficit. We extend that identity to arbitrary
endpoint pairs and to allocations whose conditional mean is still being
calibrated. The latter identity controls the full conditional laws along
the flow and proximal iterations.

Let $\mu\preceq_{\mathrm{cx}}\nu$ have finite second moments, and let
$q$ be a centered second-moment reference law.  Write
\[
 Q=\operatorname{Cov}(q),\qquad
 \Delta=\operatorname{Cov}(\nu)-\operatorname{Cov}(\mu).
\]
A lifted martingale allocation is a law $\Gamma$ of $(X,\Xi,Y)$ with
$(X,\Xi)\sim\mu\otimes q$, $Y\sim\nu$ and $\mathbb E[Y\mid X]=X$.
Its value is $\mathbb E[\Xi\cdot Y]$. Maximizing over these allocations
is equivalent, by conditional optimal transport, to the generalized
Bass problem $P_q(\mu,\nu)$.

For $A\succ0$, let $|u|_A^2=u^{\mathsf T}Au$ and let
$W_{2,A}$ denote Wasserstein distance with this quadratic ground cost.
For two kernels $\pi,\widetilde\pi$ with common initial law $\mu$, write
\[
 d_{\mu,A}(\pi,\widetilde\pi)^2
 =\int W_{2,A}(\pi_x,\widetilde\pi_x)^2\,\mu(dx).
\]
This is an upper bound for the corresponding one-step adapted
Wasserstein distance, obtained by coupling the initial variables identically.

\begin{theorem}[Covariance rigidity with an exact deficit]
\label{CV-thm:rigidity}
Suppose $Q,\Delta\succ0$, and put
\[
 P=Q^{-1/2}(Q^{1/2}\Delta Q^{1/2})^{1/2}Q^{-1/2},
 \qquad B=\operatorname{tr}(PQ).
\]
Then $PQP=\Delta$, and every lifted martingale allocation satisfies
\begin{equation}\label{CV-eq:deficit}
 2\bigl(B-\mathbb E[\Xi\cdot Y]\bigr)
 =\mathbb E|Y-X-P\Xi|_{P^{-1}}^2.
\end{equation}
Consequently
\begin{equation}\label{CV-eq:marginalgap}
 B-P_q(\mu,\nu)
 \ge\tfrac12 W_{2,P^{-1}}^2\bigl(\nu,\mu*(P_\#q)\bigr).
\end{equation}
Equality $P_q(\mu,\nu)=B$ holds if and only if
$\nu=\mu*(P_\#q)$. In that case the unique optimal martingale coupling
is the additive coupling $Y=X+P\Xi$ with $\Xi$ independent of $X$.

More generally, if a martingale coupling has a lifted allocation of
value at least $P_q(\mu,\nu)-\delta$, then its conditional laws satisfy
\begin{equation}\label{CV-eq:conditionalgap}
 d_{\mu,P^{-1}}^2\bigl(\pi,\mu(dx)(x+P\cdot)_\#q(dy)\bigr)
 \le 2\bigl(B-P_q(\mu,\nu)+\delta\bigr).
\end{equation}
The coefficient $1/2$ in \eqref{CV-eq:marginalgap} is exact for
one-point initial laws.
\end{theorem}
\begin{proof}
The martingale condition gives
$\mathbb E[(Y-X)(Y-X)^{\mathsf T}]=\Delta$. Independence and centering
give $\mathbb E[\Xi\cdot X]=0$. Expanding the right side of
\eqref{CV-eq:deficit} yields
\[
 \operatorname{tr}(P^{-1}\Delta)+\operatorname{tr}(PQ)
       -2\mathbb E[\Xi\cdot Y]=2B-2\mathbb E[\Xi\cdot Y].
\]
The law of $X+P\Xi$ is the stated convolution, so its coupling with
$Y$ proves \eqref{CV-eq:marginalgap}; conditioning on $X$ proves
\eqref{CV-eq:conditionalgap}.

The supremum over lifted martingale allocations is attained. Indeed,
their fixed marginals give tightness and uniform integrability of
$|X|^2+|\Xi|^2+|Y|^2$. Weak limits retain the martingale constraint,
and truncation followed by Cauchy--Schwarz proves continuity of the
covariance objective. If the value is $B$, an optimal allocation has
$Y=X+P\Xi$ almost surely by \eqref{CV-eq:deficit}. This proves necessity
of the convolution identity and uniqueness of its optimal martingale
law. Conversely, the independent additive allocation is feasible when
the convolution identity holds and attains $B$.

When $X$ is constant, every coupling of $P\Xi$ and $Y-X$ is a lifted
martingale allocation. Taking its infimum in the exact identity proves
equality in \eqref{CV-eq:marginalgap}.
\end{proof}

\begin{remark}
The matrix square-root expression is the covariance term familiar from
quadratic optimal transport between Gaussian laws \cite{Gelbrich1990}.
The conclusion here identifies its equality case in the martingale
problem and quantifies the discrepancy of the entire conditional
transition kernel. If the terminal law is a nondegenerate Gaussian,
Cram\'er's theorem \cite{Cramer1936} implies that saturation forces both summands
$X$ and $P\Xi$ to be Gaussian. For prescribed Gaussian initial and
terminal laws this last implication also follows directly by dividing
their characteristic functions.
\end{remark}

\subsection{Every convolution pair has an explicit latent minimizer}
The quadratic model from \cite[Example~17.27]{Ercan} allows singular
references and unbounded initial supports. The next theorem controls
its calibration from arbitrary square-integrable initializations,
including when latent strong convergence has not been established.

Let $\mu,q\in\mathcal P_2(\mathbb R^d)$, assume $q$ is centered, fix
$P\succ0$, and let $A$ be a standard-Borel random variable carrying
$X=x(A)\sim\mu$. Let $\Xi\sim q$ be independent of $A$, and set
\[
 \nu=\mu*(P_\#q),\qquad Z_*=P^{-1}X,
 \quad B=\operatorname{tr}(P\operatorname{Cov}(q)).
\]
Here $Q$ and $\Delta$ may be singular. On
$\mathsf H=L^2(\sigma(A);\mathbb R^d)$ define
\[
 V(Z)=\operatorname{MCov}(\mathcal L(Z+\Xi),\nu)-\mathbb E[Z\cdot X].
\]

\begin{theorem}[Calibration for arbitrary convolution pairs]
\label{CV-thm:convolutionflow}
The vector $Z_*$ is a global minimizer of $V$ and $\min V=B$.
For every $Z\in\mathsf H$ and every $g\in\partial V(Z)$ there is an
optimal allocation of $(A,\Xi,Y)$ with $Y\sim\nu$ and
$g(A)=\mathbb E[Y\mid A]-X$, and every such allocation satisfies
\begin{equation}\label{CV-eq:offstationary}
 2\bigl(V(Z)-B\bigr)
 =2\langle Z-Z_*,g\rangle_{\mathsf H}
      -\mathbb E|Y-X-P\Xi|_{P^{-1}}^2.
\end{equation}

The functional is invariant under constant translations of $Z$.
Let $Z_t$ be the convex subgradient flow from any $Z_0\in\mathsf H$,
and put
\[
 c_0=\mathbb E[Z_0-Z_*],\qquad \widehat Z_*=Z_*+c_0,\qquad
 D_0=\inf_{c\in\mathbb R^d}\|Z_0-Z_*-c\|_2
     =\|Z_0-\widehat Z_*\|_2.
\]
At every positive time, choose an optimal
allocation representing the element $g_t$ of least subgradient norm.
Its joint law $\pi_t=\mathcal L(X,Y_t)$ has both endpoint marginals
exact, and
\begin{align}
 \|\mathbb E[Y_t\mid A]-X\|_2&\le D_0/t,\label{CV-eq:residual}\\
 d_{\mu,P^{-1}}^2(\pi_t,\pi_*)&\le D_0^2/t,
 \qquad
 \pi_*=\mathcal L(X,X+P\Xi).\label{CV-eq:lawrate}
\end{align}
In particular the one-step adapted Wasserstein distance in the ordinary
Euclidean metric is at most
$\sqrt{\lambda_{\max}(P)}D_0/\sqrt t$.
The residual bound also holds after conditioning on $X$.
In fact the joint energy and allocation estimate is
\begin{equation}\label{CV-eq:jointbound}
 4t\bigl(V(Z_t)-B\bigr)
   +t\mathbb E|Y_t-X-P\Xi|_{P^{-1}}^2\le D_0^2.
\end{equation}
For each fixed initialization the conditional transport error is
$o(t^{-1/2})$ as $t\to\infty$.
No density, irreducibility, affine-span or compact-support assumption
is required.

For the exact proximal iteration with positive steps $h_n$, the same
bounds hold with $t$ replaced by $H_n=\sum_{k<n}h_k$, for the allocation
representing $g_n=(Z_{n-1}-Z_n)/h_{n-1}$. Thus $H_n\to\infty$ gives
convergence of the complete conditional laws from every $L^2$ start.
\end{theorem}
\begin{proof}
The map $w\mapsto Pw$ is the gradient of a convex quadratic and pushes
$Z_*+\Xi$ to $\nu$. It is consequently an optimal covariance transport.
Its conditional mean is $X$, so $0\in\partial V(Z_*)$ and
$V(Z_*)=B$. This argument also proves uniqueness of the calibrated
martingale law: every martingale allocation satisfies
\eqref{CV-eq:deficit}, whose algebra remains valid when $Q$ is singular.

The support-function representation of maximal covariance on the
fixed coupling set $\Pi(\mathcal L(A)\otimes q,\nu)$ gives the stated
subgradient representation. Choose a Polish realization of the
standard-Borel state space of $A$. The active allocations form a convex
compact set. Their conditional means have weakly compact image in
$\mathsf H$: pairing with a bounded continuous function of $A$ is
continuous, and $L^2$ approximation extends this to every test in
$\mathsf H$. Thus every subgradient, including boundary points of the
active image, has a representing allocation. For such an allocation
the endpoint second moments
give, without imposing the martingale constraint,
\[
 \mathbb E|Y-X-P\Xi|_{P^{-1}}^2
 =2B-2\mathbb E[\Xi\cdot Y]
       -2\langle P^{-1}X,g\rangle_{\mathsf H}.
\]
Since $V(Z)=\langle Z,g\rangle+\mathbb E[\Xi\cdot Y]$, this is
\eqref{CV-eq:offstationary}.

Every subgradient has mean zero, and the equality of the endpoint
means gives $V(Z+c)=V(Z)$. Hence $\widehat Z_*$ is also a minimizer and
\eqref{CV-eq:offstationary} remains valid with $Z_*$ replaced by
$\widehat Z_*$. The functional is finite, convex and globally
Lipschitz on $\mathsf H$.
Its convex subgradient semigroup is therefore global and nonexpansive.
In particular $\|Z_t-\widehat Z_*\|_2\le D_0$. The standard sharp residual
estimate for a convex subgradient flow is $\|g_t\|_2\le D_0/t$.
For completeness, the Lyapunov estimate
\[
 t^2\|g_t\|_2^2
   +2t(V(Z_t)-B)+\|Z_t-\widehat Z_*\|_2^2\le D_0^2
\]
follows by differentiating along smooth convex flows and passing by
Moreau approximation; the corresponding discrete estimate follows
from the subgradient inequalities for successive proximal points.
These are the same generic residual estimates used in the Bass-flow
paper, with their classical attribution retained there.

By \eqref{CV-eq:offstationary} and $2ab\le a^2+b^2$,
\[
 2t(V(Z_t)-B)+t\mathbb E|Y_t-X-P\Xi|_{P^{-1}}^2
 \le\|Z_t-\widehat Z_*\|_2^2+t^2\|g_t\|_2^2.
\]
The Lyapunov estimate proves \eqref{CV-eq:jointbound}.
Conditioning the coupling $(Y_t,X+P\Xi)$ on $X$ proves the conditional
and adapted transport estimates. The same argument at a proximal
point uses its discrete Lyapunov estimate.

Finally, the distance identity below gives $\int_0^\infty E(t)\,dt<\infty$.
Since $E$ is nonincreasing, $tE(t)\to0$. Energy dissipation and the
nonincreasing subgradient norm give
$(t/2)\|g_t\|_2^2\le E(t/2)$, hence $t\|g_t\|_2\to0$.
Formula \eqref{CV-eq:offstationary} and the bound
$\|Z_t-\widehat Z_*\|_2\le D_0$ then imply that the squared allocation error
is $o(t^{-1})$.
\end{proof}

\begin{corollary}[Exact transport representation and a quadratic bound]
\label{CV-cor:landscape}
For every $Z\in\mathsf H$ and every $c\in\mathbb R^d$,
\begin{equation}\label{CV-eq:landscape}
 V(Z)-B=\tfrac12\mathbb E|Z-Z_*-c|_P^2
   -\tfrac12 W_{2,P^{-1}}^2
       \bigl(P_\#\mathcal L(Z+\Xi-c),\nu\bigr).
\end{equation}
For every $g\in\partial V(Z)$,
\begin{equation}\label{CV-eq:residualalignment}
 V(Z)-B+\tfrac12\mathbb E|g|_{P^{-1}}^2
       \le\langle Z-Z_*-c,g\rangle_{\mathsf H}.
\end{equation}
In particular
\[
 0\le V(Z)-B\le
       \tfrac12\inf_{c\in\mathbb R^d}\mathbb E|Z-Z_*-c|_P^2,
 \qquad
 \|g\|_2\le2\lambda_{\max}(P)
       \inf_{c\in\mathbb R^d}\|Z-Z_*-c\|_2.
\]
\end{corollary}
\begin{proof}
For any allocation, writing $W=Z+\Xi-c$ gives
\[
 \mathbb E|PW-Y|_{P^{-1}}^2
 =\mathbb E|W|_P^2+\mathbb E|Y|_{P^{-1}}^2
       -2\mathbb E[W\cdot Y].
\]
Minimizing over allocations and using
$\mathbb E|Y|_{P^{-1}}^2=\mathbb E|X|_{P^{-1}}^2+B$
proves \eqref{CV-eq:landscape}. For a subgradient allocation,
$\mathbb E[Y-X-P\Xi\mid A]=g$. Conditional Jensen therefore gives
$\mathbb E|Y-X-P\Xi|_{P^{-1}}^2\ge\mathbb E|g|_{P^{-1}}^2$.
Insert this in \eqref{CV-eq:offstationary}, using the mean-zero property
of $g$, to obtain \eqref{CV-eq:residualalignment}. Completing the
quadratic square proves the energy bound; alternatively it follows
immediately from \eqref{CV-eq:landscape}. Cauchy--Schwarz and
$|g|_{P^{-1}}^2\ge|g|^2/\lambda_{\max}(P)$ prove the residual bound.
\end{proof}

\begin{proposition}[Exact dissipation]
\label{CV-prop:dissipation}
With the preceding notation, put $E(t)=V(Z_t)-B$ and
$\mathcal R(t)=\mathbb E|Y_t-X-P\Xi|_{P^{-1}}^2$. Then
\begin{equation}\label{CV-eq:dissipation}
 \frac{d}{dt}\|Z_t-\widehat Z_*\|_2^2=-2E(t)-\mathcal R(t)
 \quad\text{for almost every }t>0.
\end{equation}
In particular $\int_0^\infty\mathcal R(t)\,dt\le D_0^2$.
For proximal calibration the exact identity is
\[
 \|Z_{n-1}-\widehat Z_*\|_2^2-\|Z_n-\widehat Z_*\|_2^2
 =h_{n-1}\{2E_n+\mathcal R_n\}
       +h_{n-1}^2\|g_n\|_2^2.
\]
\end{proposition}
\begin{proof}
Differentiate the squared distance using $\dot Z_t=-g_t$ and apply
\eqref{CV-eq:offstationary}. For the proximal identity expand
$Z_{n-1}=Z_n+h_{n-1}g_n$ and apply the same formula.
\end{proof}


\section{Gaussian initial laws and the boundary of convex order}
\label{BF-sec:gaussianmatrix}
The Gaussian class permits a separate finite-dimensional calculation.  It
covers unbounded initial supports, allows singular initial covariances,
and identifies the failure of latent attainment on the boundary of convex
order.  The endpoint formula is the familiar additive Gaussian martingale;
the results below concern the full matrix calibration flow and its curvature.

Let $U\sim N(0,I_k)$, let $X=RU$ for a real $d\times k$ matrix $R$, and
let $\Xi\sim N(0,Q)$ be independent, where $Q\succ0$.  Set
$M=RR^{\mathsf T}\succeq0$, and take terminal law $N(0,N)$ with $N\succ0$.
For a latent variable $Z=BU$, define
\[
 S_B=BB^{\mathsf T}+Q,\qquad
 P_B=S_B^{-1/2}(S_B^{1/2}NS_B^{1/2})^{1/2}S_B^{-1/2}.
\]
Thus $P_B\succ0$, $P_BS_BP_B=N$, and the lifted functional restricted to
this Gaussian class is
\[
 \mathcal V(B)
 =\operatorname{tr}\big[(N^{1/2}S_BN^{1/2})^{1/2}\big]
       -\operatorname{tr}(BR^{\mathsf T}).
\]
The Frobenius norm of $B$ is exactly $\|BU\|_2$.  Every centered jointly
Gaussian pair $(X,Z_0)$ has such a representation with $k\le2d$.  Extra
Gaussian randomness in $Z_0$ is allowed by enlarging the initial base
sigma-field; when the base is $\sigma(X)$, the permitted starts are the
corresponding deterministic linear functions of $X$.

\begin{theorem}[Exponential calibration of every jointly Gaussian start]
\label{BF-thm:gaussianmatrix}
Suppose $\Delta=N-M\succ0$.  The full lifted Bass flow from $Z_0=B_0U$
stays jointly Gaussian with $X$: $Z_t=B_tU$, where
\begin{equation}\label{BF-eq:matrixflow}
 \dot B_t=R-P_{B_t}B_t.
\end{equation}
No commutation hypothesis is imposed.  Define
\[
 P_*=Q^{-1/2}(Q^{1/2}\Delta Q^{1/2})^{1/2}Q^{-1/2},
 \qquad B_*=P_*^{-1}R.
\]
Then $Z_*=B_*U=P_*^{-1}X$ is a global minimizer of the lifted functional
against every square-integrable latent variable on the base.  The matrix
$B_*$ is its unique minimizer in the Gaussian class, and
\[
 \min_B\mathcal V(B)
 =\operatorname{tr}\big[(Q^{1/2}\Delta Q^{1/2})^{1/2}\big].
\]
Let $\rho=\|N^{-1/2}R\|_{\rm op}<1$ and
\[
 r=\min\left\{\|B_*\|_F+\|B_0-B_*\|_F,
    \frac{\mathcal V(B_0)}{(1-\rho)\sqrt{\lambda_{\min}(N)}}\right\}.
\]
Writing $n_-=\lambda_{\min}(N)$,
$q_+=\lambda_{\max}(Q)$ and $q_-=\lambda_{\min}(Q)$, put
\[
 \kappa_r=\sqrt{\frac{n_-}{q_++r^2}}\,
               \frac{q_-}{q_-+r^2}.
\]
The solution is global, satisfies $\|B_t\|_F\le r$, and obeys
\begin{align*}
 \|B_t-B_*\|_F&\le e^{-\kappa_rt}\|B_0-B_*\|_F,\\
 \mathcal V(B_t)-\mathcal V(B_*)&\le
 e^{-2\kappa_rt}\big(\mathcal V(B_0)-\mathcal V(B_*)\big).
\end{align*}
For Brownian reference $B_s^Q$ of covariance $sQ$, the optimal martingale
is $X+P_*B_s^Q$, whose increment covariance is $s\Delta$.
\end{theorem}
\begin{proof}
The optimal Gaussian transport is $w\mapsto P_Bw$, so its conditional
mean given $U$ is $P_BBU$.  Therefore the full lifted gradient is
$(P_BB-R)U$, proving invariance and the flow equation.
The identities $P_*QP_*=\Delta$ and $P_*B_*=R$ imply
\[
 P_*(B_*B_*^{\mathsf T}+Q)P_*=M+\Delta=N.
\]
Hence the full lifted gradient vanishes at $B_*U$.  Convexity proves
global optimality, including against nonlinear square-integrable
competitors.  Direct evaluation gives $\mathcal V(B_*)=\operatorname{tr}(P_*Q)$.

Here is the curvature calculation.  For a direction $H$, put
$W=BU+\Xi$ and regress $HU$ on $W$:
\[
 HU=KW+V,\quad K=HB^{\mathsf T}S_B^{-1},\quad V\perp W,
 \quad\operatorname{Cov}(V)=HC_BH^{\mathsf T},
\]
where
\[
 C_B=I_k-B^{\mathsf T}S_B^{-1}B
       =(I_k+B^{\mathsf T}Q^{-1}B)^{-1}.
\]
Gaussianity gives the stated independence.  The covariance of $W+tHU$ is
\[
 (I_d+tK)S_B(I_d+tK)^{\mathsf T}+t^2HC_BH^{\mathsf T}.
\]
The smooth covariance functional
$\Phi(S)=\operatorname{tr}[(N^{1/2}SN^{1/2})^{1/2}]$ has derivative
$D\Phi(S_B)[D]=\tfrac12\operatorname{tr}(P_BD)$.  Thus
\begin{align*}
 D^2\mathcal V(B)[H,H]
 &=\left.\frac{d^2}{dt^2}\right|_{t=0}
    \operatorname{MCov}(\mathcal L((I_d+tK)W),N(0,N))
       +\operatorname{tr}(P_BHC_BH^{\mathsf T})\\
 &\ge\operatorname{tr}(P_BHC_BH^{\mathsf T}).
\end{align*}
The inequality holds because maximal covariance is convex in a lifted
source random variable.  For $\|B\|_F\le r$,
\[
 S_B\preceq(q_++r^2)I_d,\qquad
 P_B\succeq\sqrt{n_-/(q_++r^2)}I_d,\qquad
 C_B\succeq\frac{q_-}{q_-+r^2}I_k.
\]
Consequently
\begin{equation}\label{BF-eq:gaussianhessian}
 D^2\mathcal V(B)[H,H]\ge\kappa_r\|H\|_F^2.
\end{equation}

For confinement, Gaussian addition and the covariance variational formula give
\[
 \operatorname{tr}[(N^{1/2}S_BN^{1/2})^{1/2}]
 \ge\|N^{1/2}B\|_*.
\]
Since $\operatorname{tr}(BR^{\mathsf T})
 =\langle N^{1/2}B,N^{-1/2}R\rangle_F$, nuclear/operator-norm duality gives
\[
 \mathcal V(B)\ge(1-\rho)\|N^{1/2}B\|_*
       \ge(1-\rho)\sqrt{n_-}\,\|B\|_F.
\]
Every energy sublevel is bounded, and the smooth ODE is global.
Alternatively its velocity has Frobenius norm at most
$\sqrt{\operatorname{tr}N}+\sqrt{\operatorname{tr}M}$, since $P_BBU$ is a
conditional expectation of a variable with covariance $N$.  Convexity
also makes $\|B_t-B_*\|_F$ nonincreasing.  Together with energy decrease,
this proves both bounds in the definition of $r$.  Strong convexity on
the segment from $B_t$ to $B_*$ yields the distance estimate and the
Polyak--\L{}ojasiewicz inequality, which yields the energy estimate.
It also gives uniqueness in the Gaussian class.
At stationarity the terminal map is linear, so the path is
$P_*(B_*U+B_s^Q)=X+P_*B_s^Q$.  Its square-integrable latent certificate
proves the stated variational optimality.
\end{proof}

\begin{proposition}[Exact Gaussian Hessian and posterior covariance]
\label{BF-prop:gaussianexacthessian}
Retain $S_B,P_B,C_B$ and $K=HB^{\mathsf T}S_B^{-1}$ from the proof.
Choose any invertible $J$ with $JJ^{\mathsf T}=S_B$, and put
\[
 C=J^{\mathsf T}P_BJ,\qquad
 D=J^{\mathsf T}K^{\mathsf T}P_BJ,\qquad
 \mathcal L_C(T)=CT+TC.
\]
Then
\begin{equation}\label{BF-eq:exactmatrixhessian}
 D^2\mathcal V(B)[H,H]
 =\operatorname{tr}(P_BHC_BH^{\mathsf T})
 +\frac12\left\langle D-D^{\mathsf T},
       \mathcal L_C^{-1}(D-D^{\mathsf T})\right\rangle_F.
\end{equation}
The correction is nonnegative and vanishes exactly when $P_BK$ is
symmetric.  In an eigenbasis of $C$, with eigenvalues $c_i$, it equals
\[
 \sum_{i<j}\frac{(D_{ij}-D_{ji})^2}{c_i+c_j}.
\]
At stationarity the two posterior covariances are
\[
 \operatorname{Cov}(U\mid Y)
    =C_{B_*}=I_k-R^{\mathsf T}N^{-1}R,
 \qquad
 \operatorname{Cov}(X\mid Y)=M-MN^{-1}M.
\]
They depend only on the endpoint realization and are independent of $Q$.
\end{proposition}
\begin{proof}
Gaussian regression reduces the correction to the second derivative at
zero of
\[
 \operatorname{MCov}(\mathcal L((I_d+tK)W),N(0,N))
   =\|C+tD\|_*.
\]
Indeed, write $W=JG$ and parametrize a maximizing Gaussian coupling with
the target as $P_BJOG$, with $O$ orthogonal.  The covariance objective is
$\operatorname{tr}((C+tD)O)$.
Because $C\succ0$, its unique maximizing orthogonal matrix is $I_d$ at
zero and is smooth nearby.  Its derivative $\Omega$ is skew.  The
first-order condition that $(C+tD)O(t)$ be symmetric gives
\[
 C\Omega+\Omega C=-(D-D^{\mathsf T}).
\]
The second envelope derivative is therefore
\[
 \operatorname{tr}(D\Omega)
 =\tfrac12\langle D-D^{\mathsf T},
       \mathcal L_C^{-1}(D-D^{\mathsf T})\rangle_F.
\]
Diagonalization proves the formula and the equality criterion.
Finally,
\[
 C_{B_*}=(I_k+R^{\mathsf T}\Delta^{-1}R)^{-1}
        =I_k-R^{\mathsf T}(\Delta+RR^{\mathsf T})^{-1}R.
\]
Multiplication by $R$ and $R^{\mathsf T}$ proves the second posterior formula.
\end{proof}

\begin{remark}[A rational form of the Hessian correction]
The factor $J$ can be eliminated.  Put $F=K^{\mathsf T}P_B-P_BK$, and let
the unique skew matrix $T$ solve
\[
 P_BS_BT+TS_BP_B=F.
\]
The correction is $\tfrac12\operatorname{tr}(T^{\mathsf T}S_BFS_B)$.
For $d=2$ it reduces to
\[
 \frac{\det S_B}{\operatorname{tr}(P_BS_B)}\,F_{12}^2.
\]
Thus the entire Hessian can be evaluated with exact rational arithmetic
at rational covariance and transport matrices.  In the notation
$Z=AX$, $M\succ0$, take $B=AM^{1/2}$ and $R=M^{1/2}$.  The posterior
term is then
\[
 \operatorname{tr}\big(P_AH(M^{-1}+A^{\mathsf T}Q^{-1}A)^{-1}H^{\mathsf T}\big),
\]
with $H$ now a perturbation of $A$.  At stationarity its middle matrix is
$(M^{-1}+\Delta^{-1})^{-1}$.
\end{remark}

\begin{corollary}[Exact covariance sensitivity]
\label{BF-cor:gaussiansensitivity}
On the open matrix domain $Q\succ0$, $N-M\succ0$, the stationary
transport matrix $P_*$ depends analytically on $(M,N,Q)$.  For a smooth
variation, write $\dot\Delta=\dot N-\dot M$.  Its derivative is the unique
symmetric solution of
\[
 \dot P_*QP_*+P_*Q\dot P_*=\dot\Delta-P_*\dot QP_*.
\]
If $U_*=Q^{1/2}P_*Q^{1/2}$, then
\[
 \|Q^{1/2}\dot P_*Q^{1/2}\|_F
 \le\frac{\|Q^{1/2}(\dot\Delta-P_*\dot QP_*)Q^{1/2}\|_F}
              {2\lambda_{\min}(U_*)}.
\]
For a differentiable choice of the realization $R$, the stationary latent derivative is
$\dot B_*=-P_*^{-1}\dot P_*B_*+P_*^{-1}\dot R$.
\end{corollary}
\begin{proof}
The positive matrix square root is analytic on the positive definite
cone.  Differentiate $P_*QP_*=\Delta$ and conjugate by $Q^{1/2}$.  The
resulting Sylvester operator is $T\mapsto TU_*+U_*T$, whose eigenvalues
in Frobenius coordinates are the sums of pairs of eigenvalues of $U_*$.
Its least eigenvalue is $2\lambda_{\min}(U_*)$.  Differentiate
$B_*=P_*^{-1}R$ for the last formula.
\end{proof}

\begin{proposition}[The commuting boundary, with sharp asymptotics]
\label{BF-prop:gaussianboundary}
Suppose an orthogonal coordinate system diagonalizes $M,N,Q$, with
entries $m_i,n_i,q_i>0$ and $n_i\ge m_i$.  A diagonal initialization
$A_0=\operatorname{diag}(a_i(0))$ remains diagonal, and
\[
 \dot a_i=1-\frac{\sqrt{n_i}\,a_i}{\sqrt{m_i a_i^2+q_i}}.
\]
If $n_i>m_i$, then
\[
 a_i(t)\longrightarrow a_i^*=\sqrt{\frac{q_i}{n_i-m_i}},
 \qquad
 \lim_{t\to\infty}-\frac1t\log|a_i(t)-a_i^*|
 =\frac{(n_i-m_i)^{3/2}}{n_i\sqrt{q_i}}
\]
whenever the coordinate is not stationary initially.
If $n_i=m_i$, then $a_i(t)\to+\infty$ and
\begin{align*}
 a_i(t)&\sim\left(\frac{3q_it}{2m_i}\right)^{1/3},\\
 \mathcal V_i(a_i(t))
   &=\sqrt{n_i}\sqrt{m_i a_i(t)^2+q_i}-m_i a_i(t)
     \sim\left(\frac{m_iq_i^2}{12t}\right)^{1/3},\\
 \|D V_i(a_i(t)X_i)\|_2
   &\sim\frac{q_i}{2\sqrt{m_i}}\,
       \left(\frac{3q_it}{2m_i}\right)^{-2/3}.
\end{align*}
Although the latent coordinate diverges, its complete Bass martingale
converges under the common initial variable and Brownian motion to the
constant process $X_i$.  Its terminal coupling satisfies
\[
 \|Y_i(t)-X_i\|_2
 \sim\sqrt{q_i}\left(\frac{3q_it}{2m_i}\right)^{-1/3}.
\]
Thus a commuting pair with positive and zero covariance gaps has
exponential calibration in the positive-gap coordinates and the exact
boundary powers above in the zero-gap coordinates.  The limiting
martingale is $X+\Delta^{1/2}B$, with zero noise on $\ker\Delta$.
\end{proposition}
\begin{proof}
Every transport matrix stays diagonal, so the equations decouple.
For $n_i>m_i$, the scalar vector field has one equilibrium and has
opposite signs on its two sides.  Its derivative at equilibrium is
\[
 -\frac{\sqrt{n_i}q_i}{(m_i(a_i^*)^2+q_i)^{3/2}}
 =-\frac{(n_i-m_i)^{3/2}}{n_i\sqrt{q_i}}.
\]
The one-dimensional linearization, or direct separation of variables,
gives the displayed logarithmic rate.

If $n_i=m_i$, the vector field is positive everywhere and
\[
 \dot a_i=1-\frac{a_i}{\sqrt{a_i^2+q_i/m_i}}
 \sim\frac{q_i}{2m_i a_i^2}.
\]
Therefore $d(a_i^3)/dt\to3q_i/(2m_i)$, proving the first asymptotic.
The energy is
\[
 m_i\big(\sqrt{a_i^2+q_i/m_i}-a_i\big)
 =\frac{q_i}{\sqrt{a_i^2+q_i/m_i}+a_i}
 \sim\frac{q_i}{2a_i}.
\]
The residual is $-\dot a_iX_i$, whose $L^2$ norm is
$\sqrt{m_i}\dot a_i$.  This proves the energy and residual formulas.

Writing $p_i(a)=1/\sqrt{a^2+q_i/m_i}$ in a critical coordinate, the
path is
\[
 M_s^{a}=p_i(a)aX_i+p_i(a)B_s^{q_i}.
\]
The first coefficient tends to one, and the second tends to zero.
Before calibration the path starts at $p_i(a)aX_i$; its terminal law
is exactly $N(0,m_i)$ for every finite $a$.
Doob's inequality gives uniform-path $L^2$ convergence.  At the terminal
time independence gives the exact squared discrepancy
\[
 m_i\big(p_i(a)a-1\big)^2+q_i p_i(a)^2\sim\frac{q_i}{a^2}.
\]
This proves the sharp coupling asymptotic.  The coordinates are
independent and their equations decouple, so the mixed conclusion
follows by summing squared errors.
\end{proof}

For continuous martingale laws, let $\Pi_{\rm bc}$ denote the bicausal
couplings for their completed natural filtrations.  Under such a coupling,
the conditional future of either process given the joint past is its
conditional future given its own past.  We include the initial discrepancy
in the martingale quadratic-variation cost:
\[
 d_{{\rm bc},[\cdot]}(\mathsf P_0,\mathsf P_1)^2
 =\inf_{\Gamma\in\Pi_{\rm bc}(\mathsf P_0,\mathsf P_1)}
  \mathbb E_\Gamma\left[|M_0^1-M_0^0|^2
            +\operatorname{tr}[M^1-M^0]_1\right].
\]
This is the martingale form of the adapted cost in \cite{BBBE2020},
with the initial term made explicit for varying initial laws.

\begin{corollary}[An exact adapted error for Gaussian calibration]
\label{BF-cor:gaussianadaptedexact}
For positive semidefinite matrices $C,D$, define their Gaussian
Wasserstein distance by
\[
 \mathfrak b(C,D)^2=\operatorname{tr}C+\operatorname{tr}D
       -2\operatorname{tr}\big[(C^{1/2}DC^{1/2})^{1/2}\big].
\]
The Gaussian Bass path associated with a latent matrix $B$ has independent
initial state and increments, with initial covariance and noise covariance
\[
 K_B=P_BBB^{\mathsf T}P_B=N-P_BQP_B,\qquad
 \Sigma_B=P_BQP_B.
\]
For any two such Gaussian martingale laws $\mathsf P_0,\mathsf P_1$,
\begin{equation}\label{BF-eq:gaussianadaptedexact}
 d_{{\rm bc},[\cdot]}(\mathsf P_0,\mathsf P_1)^2
   =\mathfrak b(K_0,K_1)^2+\mathfrak b(\Sigma_0,\Sigma_1)^2.
\end{equation}
The formula includes singular covariance matrices.  In particular,
the exact error to the optimal endpoint martingale is
\[
 d_{{\rm bc},[\cdot]}(\mathcal L(M^B),\mathsf P_*)^2
   =\mathfrak b(K_B,M)^2+\mathfrak b(\Sigma_B,\Delta)^2.
\]
In a scalar critical coordinate of
Proposition~\ref{BF-prop:gaussianboundary}, the right side is
\[
 m_i\big(p_i(a_i)a_i-1\big)^2+q_i p_i(a_i)^2
\]
once $a_i>0$.  Hence the boundary exponent $1/3$ is exact for this
adapted path distance as well as for the displayed terminal coupling.
\end{corollary}
\begin{proof}
The covariance formula is the standard Gaussian quadratic transport
formula.  We recall the path calculation, which is the matrix version
of the deterministic-volatility examples in \cite{BBBE2020}.
Under a bicausal coupling both canonical coordinates remain martingales.
Their initial cost is at least $\mathfrak b(K_0,K_1)^2$.
The cross-quadratic variation has a density $C_s$ whose block matrix
\[
 \begin{pmatrix}\Sigma_0&C_s\\C_s^{\mathsf T}&\Sigma_1\end{pmatrix}
 \succeq0
\]
for almost every $s$.  The matrix Cauchy--Schwarz variational formula
implies
\[
 \operatorname{tr}C_s\le
  \operatorname{tr}\big[(\Sigma_0^{1/2}\Sigma_1
                                    \Sigma_0^{1/2})^{1/2}\big].
\]
Integration proves the lower bound for the quadratic-variation cost.
For equality, take an optimal Gaussian coupling of the initial states,
independent of a pair of Brownian motions with a constant covariance
coupling that attains the displayed matrix bound.  Joint Brownian future
increments are independent of both pasts and both initial states, so
this coupling is bicausal, including when a covariance is singular.
Its cost is the claimed sum.
The Bass heat map is linear, giving $K_B,\Sigma_B$ as stated.
At the stationary point these are $M,\Delta$.  The scalar formula
follows by substitution and the positivity of $a_i$ at all sufficiently
large times.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{Gaussian-Bass-Boundary.pdf}
\caption{Exact critical Gaussian calibration for $m=n=q=1$ and $a(0)=0$.
The curves are parametrized by
$t=a+a^3/3+\{(1+a^2)^{3/2}-1\}/3$.
The latent coordinate diverges as $(3t/2)^{1/3}$, while the energy and
adapted martingale-law error have order $t^{-1/3}$ and the residual has
order $t^{-2/3}$. Dashed curves show the stated asymptotic formulas.}
\label{CG-fig:boundary}
\end{figure}

\begin{remark}[Nonattainment on a deterministic direction]
If $N-M$ is singular while $N\succ0$, the Gaussian matrix problem has
no finite stationary matrix.  A stationary matrix would satisfy
$P_BB=R$ and therefore $P_BQP_B=N-M$, which is positive definite.
More generally, a full-dimensional Gaussian reference and a full-span
target admit no globally finite common-potential Bass representation
whose conditional martingale variance vanishes in a fixed nonzero
direction.  Indeed, conditional variance zero makes that component of
the terminal convex-gradient map constant almost everywhere under a
translated everywhere-positive Gaussian density.  It is then constant
Lebesgue-almost everywhere and hence constant under every other such
translate, forcing the complete terminal law into one hyperplane.
The boundary limit above is consequently a limit of Bass martingales
that has no such finite latent representation in the full space.
\end{remark}

\end{document}